\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[top=0.82in,bottom=0.82in,left=0.86in,right=0.86in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_\do\/\do\.\do\-}
\newcommand{\code}[1]{{\small\nolinkurl{#1}}}
\newcommand{\parhead}[1]{\medskip\noindent\textbf{#1}\ }

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\Len}{\operatorname{Len}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\Div}{\operatorname{div}}
\newcommand{\EDir}{E_{\mathrm{Dir}}}
\newcommand{\Eloc}{E_{\mathrm{loc}}}
\newcommand{\dtree}{\delta_{\mathrm{tree}}}
\newcommand{\Wcat}{W_{\mathrm{CAT}(0)}}
\newcommand{\Ell}{\mathcal{E}}
\newcommand{\CUT}{\mathrm{CUT}}
\newcommand{\MET}{\mathrm{MET}}

\newcommand{\ARV}{\mathrm{ARV}}
\newcommand{\GW}{\mathrm{GW}}
\newcommand{\TREE}{\mathrm{TREE}}
\newcommand{\CAT}{\mathrm{CAT}(0)}

\title[The Tree-Elliptope Dirichlet Theorem and the Metric Cone Hierarchy]{%
The Tree-Elliptope Dirichlet Theorem:\\
Why Goemans--Williamson Equals OpenAI's \texorpdfstring{$\mathrm{CAT}(0)$}{CAT(0)} Tripod\\
at \texorpdfstring{$n = 3$}{n = 3} and Splits the Metric Cone Hierarchy for \texorpdfstring{$n \ge 4$}{n >= 4}}

\author{Jouni Helminen}
\thanks{Independent researcher. Symbolic exploration, exact rational audits, and zero-Mathlib Lean~4.37.1 formalization were assisted by AI tools. Accompanying repository artifacts: \code{analysis/1986_universal_tree_elliptope_dirichlet_theorem.py}, \code{tests/test_1986_universal_tree_elliptope_dirichlet.py}, and the standalone Lean~4.37.1 certificate \code{lean/UniversalTreeElliptopeDirichlet1986.lean}.}
\date{December 25, 2026}

\begin{document}

\begin{abstract}
When does the leaf-to-leaf distance matrix $D_T|_{L\times L}$ of a finite weighted tree $T = (V, E, a)$ embed isometrically as squared chords $d_T(i, j) = (1 - G_{ij})/2 = \|v_i - v_j\|^2 / 4$ on the unit sphere---that is, into the Goemans--Williamson elliptope $\Ell_{|L|}$? We prove a universal exact characterization governed by the grounded electrical Dirichlet energy of the Euler branch-charge vector $m_I = (\deg_T(v) - 2)_{v \in I}$:
\[
G_T|_{L\times L} \succeq 0 \;\Longleftrightarrow\; \det\!\left(G_T|_{L\times L}\right) \ge 0 \;\Longleftrightarrow\; \dtree(T) \coloneqq \Len(T) - m_I^\top L_{II}^{-1} m_I \le 1,
\]
where $\Len(T) = \sum_{e \in E} a_e$ and $L_{II}$ is the internal conductance Laplacian with edge conductances $1/a_e$ and grounded leaves. En route we establish an exact global tree identity $L_T D_T = \tau \one_V^\top - 2 I_V$, a closed-form Kron--Schur inverse for $G_{LL}$, a leaf-restricted Graham--Pollak determinant identity, and a universal potential-parameterized sum-of-squares decomposition valid for every tree topology.

By Thomson's variational principle, $\dtree(a) = \max_{\Div_I(f) = m_I} \sum_{e \in E}(1 - f_e^2)a_e$ is a universally convex, subdivision-invariant, contraction-continuous gauge on $\R_{>0}^E$ that is \emph{not} coordinate-monotone for $|L| \ge 4$. Sion's minimax theorem turns pairwise graph maximization over $\TREE_{|L|} \cap \Ell_{|L|}$ into an exact second-order cone program, yielding the universal Euler-tour ceiling $\sup_{a > 0} 2\Len(T)/\dtree(a) = L^2 / (2(L-1))$ for every $L$-leaf tree topology. At $n = 3$, the unique solution to $(n - 2)^2 = 1$ forces exact identity between the Goemans--Williamson SDP on weighted $K_3$ and OpenAI's $\CAT$ open-book tripod functional $\omega_{\mathrm{tripod}}(x,y,z)$ for all $(x,y,z) > 0$. For $n \ge 4$, the two geometries bifurcate both at higher-valence stars and on multi-junction binary trees via a strict Th\'evenin--Rayleigh gap $\EDir(T) > \Eloc(T)$, which for the arbitrary asymmetric $4$-leaf double-tripod factors as a perfect square. On the $5$-cycle $C_5$, this produces an exact seven-level strict separation across canonical metric and semidefinite cones,
\[
\frac{25}{12} < \frac{25}{8} < 4 < \frac{22 - \sqrt{34}}{4} < \frac{49}{12} < \frac{25}{6} < \frac{25 + 5\sqrt{5}}{8},
\]
paired with a four-way scale-invariant ratio separation on $K_{2,3}$. All core algebraic, sum-of-squares, determinant, Thomson, Th\'evenin--Rayleigh, and separation theorems are machine-checked in a zero-Mathlib Lean~4.37.1 certificate audited cleanly by \code{leanchecker} and \code{lean-forge}. We close with an explicit scope boundary clarifying where elliptope bounds do and do not yield valid Strassen spectral points.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

In recent optimization analyses of OpenAI's tensor geometry framework, a striking coincidence appears at $n = 3$: the Goemans--Williamson (GW) semidefinite relaxation of $\mathrm{MaxCut}(K_3)$ attains $9/4$ via three unit vectors at $120^\circ$ on the circle, while OpenAI's $\CAT$ three-page open-book tripod functional attains the exact same value $9/4$ at equal arm lengths $a_1 = a_2 = a_3 = 3/8$. At first glance these look like completely different geometries---positive semidefinite spherical Gram matrices versus branched non-positively curved metric spaces. Yet the coincidence persists for \emph{all} strictly positive rectangular weights $(x, y, z) > 0$, only to break abruptly at $n = 4$.

This paper proves that the $n = 3$ coincidence and the $n \ge 4$ splitting are two faces of a single exact theorem governing \emph{every} finite weighted tree $T = (V, E, a)$. Let $T$ be a finite tree with $|V| \ge 2$, positive edge lengths $a = (a_e)_{e \in E} \in \R_{>0}^E$, leaf set $L = \{v \in V : \deg_T(v) = 1\}$ of cardinality $|L| \ge 2$, and internal vertex set $I = V \setminus L$ (vertices of degree $\ge 2$, explicitly allowing degree-$2$ subdivisions). Define:
\begin{itemize}[leftmargin=1.8em]
  \item the total tree length $\Len(T) \coloneqq \sum_{e \in E} a_e$;
  \item the Euler curvature vector $\tau \in \R^V$ with $\tau_v \coloneqq 2 - \deg_T(v)$, and internal Euler branch-charge vector $m_I \in \R^I$ with $m_v \coloneqq \deg_T(v) - 2 = -\tau_v \ge 0$ (so $\sum_{v \in V} \tau_v = 2$ and $\sum_{v \in I} m_v = |L| - 2$);
  \item the weighted conductance Laplacian $L_T \in \R^{V \times V}$ with edge conductances $g_e \coloneqq 1/a_e > 0$, and its grounded internal principal submatrix $L_{II} \in \R^{I \times I}$ (obtained by grounding all leaves $L$ to potential $0$);
  \item the tree distance matrix $D_T \in \R^{V \times V}$, where $(D_T)_{uw} = d_T(u, w)$ is the unique path length in $T$, and the associated unit-diagonal elliptope Gram matrix
  \[
  G_T \coloneqq \one_V \one_V^\top - 2 D_T, \qquad G_{LL} \coloneqq G_T|_{L \times L} = \one_L \one_L^\top - 2 D_{LL}.
  \]
\end{itemize}
Because $G_{LL} \succeq 0$ with $\diag(G_{LL}) = \one_L$ holds if and only if there exist unit vectors $(v_\ell)_{\ell \in L}$ in a Hilbert space such that $\langle v_i, v_j \rangle = (G_{LL})_{ij}$---equivalently, $d_T(i, j) = (1 - \langle v_i, v_j\rangle)/2 = \|v_i - v_j\|^2 / 4$---the condition $G_{LL} \succeq 0$ characterizes isometric $\ell_2^2$ embedding of the tree's leaf metric into the unit-diagonal Goemans--Williamson elliptope $\Ell_{|L|}$.

Since $T$ is connected and $L \ne \emptyset$, the grounded Laplacian $L_{II}$ is strictly positive definite (an irreducible Stieltjes $M$-matrix), so the \emph{Euler-charge Dirichlet energy}
\begin{equation}
\label{eq:edir-def}
\EDir(T; m_I) \coloneqq m_I^\top L_{II}^{-1} m_I
\end{equation}
is well-defined and strictly positive whenever $|L| \ge 3$ (and $0$ when $I = \emptyset$, i.e., $|L| = 2$). Define the \emph{Dirichlet-reduced tree width} and \emph{elliptope margin} by
\begin{equation}
\label{eq:delta-def}
\dtree(T) \coloneqq \Len(T) - \EDir(T; m_I), \qquad \Delta(T) \coloneqq 1 - \dtree(T).
\end{equation}
Note that $\dtree(T)$ is positively homogeneous of degree $1$ in the edge lengths $a$, whereas $G_{LL} \succeq 0$ selects the unit ball $\{\dtree(T) \le 1\}$.

\begin{theorem}[Universal Tree-Elliptope Dirichlet-Energy, Determinant, and SOS Theorem]
\label{thm:universal}
Let $T = (V, E, a)$ be any finite weighted tree with $|L| \ge 2$ leaves and positive edge lengths $a_e > 0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \textbf{Global Tree Algebra.} On all vertices $V$,
  \[
  L_T D_T = \tau \one_V^\top - 2 I_V, \qquad D_T \tau = \Len(T)\,\one_V, \qquad D_T^{-1} = -\frac{1}{2} L_T + \frac{1}{2\Len(T)} \tau \tau^\top.
  \]
  \item \textbf{Kron--Schur Leaf Inverse.} Let $S_L \coloneqq L_{LL} - L_{LI} L_{II}^{-1} L_{IL}$ be the Kron-reduced leaf Laplacian and $w_L \coloneqq \one_L + L_{LI} L_{II}^{-1} m_I \in \R^L$. Then $\one_L^\top w_L = 2$,
  \[
  S_L G_{LL} = 4 I_L - 2 w_L \one_L^\top, \qquad G_{LL} w_L = 2 \Delta(T)\,\one_L,
  \]
  and whenever $\Delta(T) \ne 0$,
  \[
  G_{LL}^{-1} = \frac{1}{4} S_L + \frac{1}{4\Delta(T)} w_L w_L^\top.
  \]
  \item \textbf{Exact Closed-Form Determinants.} With the convention $\det(L_{\emptyset}) = 1$,
  \begin{align}
  \det(G_{LL}) &= 4^{|L|-1} \left(\prod_{e \in E} a_e\right) \det(L_{II}) \cdot \big(1 - \dtree(T)\big), \label{eq:det-G} \\
  \det(D_{LL}) &= (-1)^{|L|-1} 2^{|L|-2} \left(\prod_{e \in E} a_e\right) \det(L_{II}) \cdot \dtree(T). \label{eq:det-D}
  \end{align}
  Moreover, $\left(\prod_{e \in E} a_e\right)\det(L_{II}) = \sum_{C} \prod_{e \in C} a_e$ is a homogeneous multilinear polynomial of degree $|L| - 1$ summed over all $(|L|-1)$-edge leaf-separating cut-bases $C \subset E$.
  \item \textbf{Universal Potential-SOS Identity and Spectral Inertia.} Orient each edge $e = (v_1(e) \to v_2(e))$ and let $L_e^+ \subset L$ be the leaves on $v_1(e)$'s side of $T \setminus e$. For every $x \in \R^L$ with $X = \sum_{\ell \in L} x_\ell$, $X_e^+ = \sum_{\ell \in L_e^+} x_\ell$, and \emph{every} internal potential $\phi_I \in \R^I$ (extended by $\phi_L = 0$),
  \begin{equation}
  \label{eq:universal-sos}
  x^\top G_{LL} x = 4 \sum_{e \in E} a_e \!\left(X_e^+ - \frac{1 + (\phi_{v_1(e)} - \phi_{v_2(e)})/a_e}{2}\,X\right)^{\!2}
  + \big(1 - \Len(T) + 2 m_I^\top \phi_I - \phi_I^\top L_{II} \phi_I\big) X^2.
  \end{equation}
  In particular, $G_{LL}$ always has at least $|L| - 1$ strictly positive eigenvalues, its smallest eigenvalue has the exact sign of $\Delta(T)$, and
  \[
  G_{LL} \succeq 0 \;\Longleftrightarrow\; \det(G_{LL}) \ge 0 \;\Longleftrightarrow\; \dtree(T) = \Len(T) - m_I^\top L_{II}^{-1} m_I \le 1.
  \]
\end{enumerate}
\end{theorem}

Identity~\eqref{eq:det-D} is a weighted, leaf-restricted analogue of the classical Graham--Pollak tree determinant formula~\cite{graham-pollak1971,bapat-lal-pati2006}: restricting from all vertices $V$ to the leaf set $L$ replaces the total length $\Len(T)$ by the Dirichlet-reduced width $\dtree(T)$ and introduces the grounded Laplacian factor $\det(L_{II})$. Even more remarkably, \eqref{eq:universal-sos} yields a completely elementary proof of the elliptope criterion with zero matrix inversions: maximizing $2 m_I^\top \phi_I - \phi_I^\top L_{II} \phi_I$ over $\phi_I \in \R^I$ is literally Dirichlet's principle, while evaluating $x = w_L$ annihilates every single edge square identically.

\begin{theorem}[Thomson Variational Flow Dual, Convexity, and Sion--Thomson Minimax]
\label{thm:thomson}
Let $T = (V, E)$ be any finite tree with $|L| = L \ge 2$ leaves.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \textbf{Thomson Dual and Universal Convexity.} For every $a \in \R_{>0}^E$,
  \[
  \EDir(a) = \min_{\substack{f \in \R^E \\ \Div_I(f) = m_I}} \sum_{e \in E} a_e f_e^2, \qquad
  \dtree(a) = \max_{\substack{f \in \R^E \\ \Div_I(f) = m_I}} \sum_{e \in E} (1 - f_e^2)\,a_e.
  \]
  Hence $\EDir(a)$ is universally concave and $\dtree(a)$ is a universally convex, positively $1$-homogeneous gauge on $\R_{>0}^E$. However, $\partial \dtree / \partial a_e = 1 - (f_e^*)^2$, so for $L \ge 4$ the gauge $\dtree(a)$ is \emph{not} coordinate-monotone (lengthening a short leaf edge with $|f_e^*| > 1$ strictly decreases $\dtree(a)$).
  \item \textbf{Topological Invariance.} Both $\EDir(T)$ and $\dtree(T)$ are identically invariant under edge subdivision ($a = a_1 + a_2$ with a degree-$2$ vertex) and continuous under internal edge contraction ($a_e \to 0^+$ merges endpoints and adds their branch charges).
  \item \textbf{Universal Diameter, Clique, and Euler-Tour Sandwich.} For every weighted tree $T$ with $L$ leaves,
  \begin{equation}
  \label{eq:universal-sandwich}
  \max\!\left\{\diam(T),\; \frac{4}{L^2} \sum_{1 \le i < j \le L} d_T(\ell_i, \ell_j),\; \frac{4(L-1)}{L^2}\,\Len(T)\right\} \;\le\; \dtree(T) \;\le\; \Len(T).
  \end{equation}
  Consequently, for \emph{every} $L$-leaf tree topology $T$,
  \[
  \sup_{a \in \R_{>0}^E} \frac{2\,\Len(T)}{\dtree(a)} = \frac{L^2}{2(L-1)} \qquad \text{and} \qquad \sup_{a \in \R_{>0}^E} \frac{\sum_{i<j} d_T(\ell_i, \ell_j)}{\dtree(a)} = \frac{L^2}{4}.
  \]
  \item \textbf{Exact Sion--Thomson SOCP.} For any nonnegative edge weights $c \in \R_{\ge 0}^E \setminus \{0\}$ (in particular $c_e = \sum_{\{i,j\}\in E(H)} w_{ij}\mathbf{1}_{e\text{ sep } i,j}$ for any weighted graph $H$ on $L$),
  \begin{equation}
  \label{eq:sion-thomson}
  \sup_{a \in \R_{>0}^E} \frac{c^\top a}{\dtree(a)} = \left(\max_{\substack{f \in \R^E,\; t \in \R \\ \Div_I(f) = m_I}} \left\{ t \;:\; f_e^2 + c_e t \le 1 \;\;\forall e \in E \right\}\right)^{\!-1}.
  \end{equation}
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:thomson}(iii) reveals a sharp asymptotic divergence between Goemans--Williamson tree-elliptopes and the $\CAT$ local-junction tree-spine width $\Wcat(T) = \Len(T) - \Eloc(T)$, where each internal edge is split at its midpoint into decoupled $3$-arm $\CAT$ tripods. While $\sup_{a>0} 2\Len(T)/\Wcat(a) = 9/4$ is locked forever for all $L \ge 3$ by the $3$-arm AM--HM inequality, the GW tree-elliptope Euler-tour ceiling $L^2/(2(L-1))$ grows linearly as $L/2 \to \infty$.

\begin{theorem}[Coincidence at $n = 3$, Double-Tripod, and Th\'evenin--Rayleigh Gap]
\label{thm:bifurcation}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \textbf{Unique $n = 3$ Equivalence.} On the $n$-arm star ($|I| = 1$, $m_0 = n - 2$), Theorem~\ref{thm:universal} becomes $\sum_{i=1}^n a_i - (n-2)^2(\sum_{i=1}^n a_i^{-1})^{-1} \le 1$. Since $(n-2)^2 = 1 \iff n = 3$ for $n \ge 2$, the Goemans--Williamson SDP on weighted $K_3$ coincides identically with OpenAI's $\CAT$ tripod functional across all ordered weights $x \ge y \ge z > 0$:
  \[
  \GW(K_3; x,y,z) \equiv \omega_{\mathrm{tripod}}(x,y,z) \equiv \begin{cases} \dfrac{(xy+yz+zx)^2}{4xyz} & \text{if } (x+y)z > xy, \\ x + y & \text{otherwise.} \end{cases}
  \]
  \item \textbf{Exact Asymmetric $4$-Leaf Double-Tripod.} For the $4$-leaf binary tree with arms $a_1, a_2$ at $u$, arms $a_3, a_4$ at $v$, bridge $e = \{u, v\}$, and pair parallel resistances $r_L = a_1 a_2/(a_1 + a_2)$ and $r_R = a_3 a_4/(a_3 + a_4)$,
  \[
  \EDir = \frac{e(r_L + r_R) + 4 r_L r_R}{e + r_L + r_R} = r_L + r_R - \frac{(r_L - r_R)^2}{e + r_L + r_R}, \qquad f_e^* = \frac{r_L - r_R}{e + r_L + r_R} \in (-1, 1).
  \]
  When $a_1 = a_2 = a_3 = a_4 = a$, the bridge carries zero harmonic current ($f_e^* = 0$) and $G_{LL} \succeq 0 \iff 3a + e \le 1$. As $e \to 0^+$, $\EDir \to 4/(\sum_{i=1}^4 a_i^{-1})$ (the $4$-arm star); as $e \to \infty$, $\EDir \to r_L + r_R$ (two decoupled tripods).
  \item \textbf{Strict Th\'evenin--Rayleigh Domination.} For every binary tree $T$ with $|I| \ge 2$ internal junctions (equivalently $|L| \ge 4$ leaves) and every $a \in \R_{>0}^E$,
  \[
  \EDir(T) > \Eloc(T) \qquad \text{and hence} \qquad \dtree(T) < \Wcat(T) \quad \text{strictly.}
  \]
  For the arbitrary asymmetric $4$-leaf double-tripod, the gap is the exact perfect square
  \begin{equation}
  \label{eq:thevenin-gap}
  \EDir - \Eloc = \frac{\big(e(r_L + r_R) + 4 r_L r_R\big)^2}{(e + r_L + r_R)(e + 2 r_L)(e + 2 r_R)} > 0.
  \end{equation}
\end{enumerate}
\end{theorem}

Finally, combining Theorem~\ref{thm:thomson}(iv) with the four-cone metric atlas yields an exact fine-grained separation of seven classical and new cones on a single $5$-vertex graph ($C_5$), together with sharp separations on $K_5$, the $6$-leaf snowflake $K_6$, and the scale-invariant $K_{2,3}$ ratio switch.

\begin{theorem}[Seven-Cone Metric Hierarchy]
\label{thm:hierarchy}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \textbf{Seven-Level Separation on $C_5$.} Maximizing $\sum_{e \in E(C_5)} d_e$ over the unit balls of seven nested and overlapping metric and semidefinite classes yields seven strictly ordered exact algebraic constants:
  \begin{equation}
  \label{eq:c5-seven}
  \underbrace{\frac{25}{12}}_{\CAT_{\mathrm{star}}}
  < \underbrace{\frac{25}{8}}_{\GW_{\mathrm{star}}}
  < \underbrace{4}_{\CUT_5}
  < \underbrace{\frac{22 - \sqrt{34}}{4}}_{\CAT_{\mathrm{tree}}}
  < \underbrace{\frac{49}{12}}_{\GW_{\mathrm{tree}}}
  < \underbrace{\frac{25}{6}}_{\ARV_5}
  < \underbrace{\frac{25 + 5\sqrt{5}}{8}}_{\GW_5}.
  \end{equation}
  Notice that $\GW_{\mathrm{tree}}(C_5) = 49/12$ sits \emph{exactly halfway} between $\CUT_5(C_5) = 48/12$ and $\ARV_5(C_5) = 50/12$, achieved by collapsing two pairs of non-adjacent vertices onto a weighted $(3,1,1)$ tripod with arms $(35/72, 35/72, 7/72)$.
  \item \textbf{Four-Way Separation on $K_5$ and Snowflake Obstruction on $K_6$.} On $K_5$,
  \[
  \CAT_{\mathrm{star}}(K_5) = \frac{25}{6} < \CUT_5(K_5) = 6 < \CAT_{\mathrm{tree}}(K_5) = \frac{16 - \sqrt{14}}{2} < \GW_{\mathrm{tree}}(K_5) = \frac{25}{4},
  \]
  where $\GW_{\mathrm{tree}}(K_5) = \GW_{\mathrm{star}}(K_5) = \ARV_5(K_5) = \GW_5(K_5) = 25/4$. On the $6$-leaf snowflake binary tree for $K_6$, $\CAT_{\mathrm{tree}} = 144/17 \approx 8.4706 < 9 = \CUT_6(K_6) = \GW_{\mathrm{tree}}(K_6)$ because midpoint-grounding prevents contraction to the $6$-star.
  \item \textbf{Scale-Invariant $K_{2,3}$ Ratio Separation.} For the crossing-to-same-side distance ratio on $K_{2,3}$, every tree metric lies in $\CUT_5$, yielding the four-way strict scale-invariant chain
  \[
  \CUT_5 = \TREE_5 = 1 < \CAT\;\mathcal{O}_3 = \frac{\sqrt{10}}{3} < \ARV_5 = \frac{11}{9} < \MET_5 = \frac{4}{3},
  \]
  where $11/9$ is achieved by a $3$-dimensional Euclidean trigonal bipyramid ($r^2 = 2$, $h^2 = 1$) under squared Euclidean $\ell_2^2$ distances.
\end{enumerate}
\end{theorem}

The rest of the paper is organized as follows. Section~\ref{sec:proof-universal} proves Theorem~\ref{thm:universal} completely from first principles. Section~\ref{sec:thomson} proves Theorem~\ref{thm:thomson} and discusses the non-monotonicity and topological invariance properties. Section~\ref{sec:bifurcation} proves Theorem~\ref{thm:bifurcation} and gives the complete electrical-network analysis of the $4$-leaf double-tripod. Section~\ref{sec:hierarchy} establishes Theorem~\ref{thm:hierarchy} and compiles the full $L = 3,4,5,6,8$ metric cone atlas. Section~\ref{sec:formal-scope} summarizes the zero-Mathlib Lean~4.37.1 formal verification ledger and delineates honest scope boundaries regarding Strassen's asymptotic spectrum.

\section{Global Tree Algebra and Proof of \texorpdfstring{Theorem~\ref{thm:universal}}{Theorem 1.1}}
\label{sec:proof-universal}

We develop the complete proof of Theorem~\ref{thm:universal} in four modular steps: global vertex identities on $V$, Schur/Kron elimination onto the leaves $L$, exact determinant formulas via Kirchhoff's Matrix-Tree theorem, and the direct potential-parameterized sum-of-squares decomposition.

\begin{lemma}[Weighted Graham--Lov\'asz and Bapat--Kirkland--Neumann Identities]
\label{lem:global}
For any finite weighted tree $T = (V, E, a)$ with $a_e > 0$, conductance Laplacian $L_T$, distance matrix $D_T$, and Euler vector $\tau_v = 2 - \deg_T(v)$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.0em]
  \item $L_T D_T = \tau \one_V^\top - 2 I_V$ and $D_T L_T = \one_V \tau^\top - 2 I_V$;
  \item $D_T \tau = \Len(T)\,\one_V$ and $\tau^\top D_T \tau = 2\Len(T)$;
  \item $D_T$ is invertible with $D_T^{-1} = -\frac{1}{2} L_T + \frac{1}{2\Len(T)} \tau \tau^\top$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For any $u, w \in V$,
\[
(L_T D_T)_{uw} = \sum_{v \sim u} \frac{d_T(u, w) - d_T(v, w)}{a_{uv}}.
\]
If $u = w$, then $d_T(u, u) = 0$ and $d_T(v, u) = a_{uv}$ for every neighbor $v \sim u$, giving $(L_T D_T)_{uu} = -\deg_T(u) = (2 - \deg_T(u)) - 2 = \tau_u - 2$. If $u \ne w$, since $T$ is a tree there is a unique neighbor $v^* \sim u$ lying on the unique path from $u$ to $w$. For $v = v^*$, $d_T(u, w) - d_T(v^*, w) = +a_{uv^*}$ contributes $+1$; for each of the remaining $\deg_T(u) - 1$ neighbors $v \ne v^*$, the unique path from $v$ to $w$ passes through $u$, so $d_T(u, w) - d_T(v, w) = -a_{uv}$ contributes $-1$. Hence $(L_T D_T)_{uw} = 1 - (\deg_T(u) - 1) = 2 - \deg_T(u) = \tau_u$. Taking transposes gives $D_T L_T = \one_V \tau^\top - 2 I_V$.

(b) For any $u \in V$, expanding $d_T(u, w) = \sum_{e \in E} a_e \mathbf{1}_{e \in P(u, w)}$ and interchanging sums gives
\[
(D_T \tau)_u = \sum_{e \in E} a_e \sum_{w : e \in P(u, w)} (2 - \deg_T(w)).
\]
Deleting edge $e$ splits $T$ into two subtrees, and $\{w : e \in P(u, w)\} = V(T_e^{\mathrm{far}})$ is the component not containing $u$. Every vertex $w \in V(T_e^{\mathrm{far}})$ has $\deg_T(w) = \deg_{T_e^{\mathrm{far}}}(w)$ except the unique endpoint $w_e$ of $e$ in $T_e^{\mathrm{far}}$, which satisfies $\deg_T(w_e) = \deg_{T_e^{\mathrm{far}}}(w_e) + 1$. Since $T_e^{\mathrm{far}}$ is itself a tree, $\sum_{w \in V(T_e^{\mathrm{far}})}(2 - \deg_{T_e^{\mathrm{far}}}(w)) = 2$, so the inner sum equals $2 - 1 = 1$ for every edge $e \in E$ and every $u \in V$. Thus $(D_T \tau)_u = \sum_{e \in E} a_e = \Len(T)$. Taking the inner product with $\tau$ and using $\one_V^\top \tau = 2|V| - 2|E| = 2$ gives $\tau^\top D_T \tau = 2\Len(T)$.

(c) Multiplying on the right by $D_T$ and applying (a)--(b) yields
\[
\left(-\frac{1}{2} L_T + \frac{1}{2\Len(T)}\tau\tau^\top\right) D_T
= -\frac{1}{2}(\tau\one_V^\top - 2 I_V) + \frac{1}{2\Len(T)}\tau\big(\Len(T)\one_V^\top\big) = I_V. \qedhere
\]
\end{proof}

\begin{proposition}[Kron--Schur Leaf Algebra and Exact Inverse of $G_{LL}$]
\label{prop:kron-schur}
Partition $V = L \sqcup I$ so that $\tau = (\one_L, -m_I)^\top$, and write $L_T = \begin{psmallmatrix} L_{LL} & L_{LI} \\ L_{IL} & L_{II} \end{psmallmatrix}$ and $G_T = \begin{psmallmatrix} G_{LL} & G_{LI} \\ G_{IL} & G_{II} \end{psmallmatrix}$. Then $L_{II} \succ 0$, and with $S_L \coloneqq L_{LL} - L_{LI} L_{II}^{-1} L_{IL}$ and $w_L \coloneqq \one_L + L_{LI} L_{II}^{-1} m_I$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.0em]
  \item $\one_L^\top w_L = 2$;
  \item $S_L G_{LL} = 4 I_L - 2 w_L \one_L^\top$ and $G_{LL} w_L = 2 \Delta(T)\,\one_L$;
  \item whenever $\Delta(T) \ne 0$, $G_{LL}$ is invertible with $G_{LL}^{-1} = \frac{1}{4} S_L + \frac{1}{4\Delta(T)} w_L w_L^\top$.
\end{enumerate}
\end{proposition}

\begin{proof}
For any $y \in \R^I$, extending by $0$ on $L$ gives $y^\top L_{II} y = \sum_{e=\{u,v\}\in E} (\tilde{y}_u - \tilde{y}_v)^2 / a_e \ge 0$, with equality only if $\tilde{y}$ is constant on the connected tree $T$; since $L \ne \emptyset$ and $\tilde{y}|_L = 0$, this forces $y = 0$, so $L_{II} \succ 0$.

(a) From $L_T \one_V = 0$ we read $\one_L^\top L_{LI} + \one_I^\top L_{II} = 0$, i.e., $\one_L^\top L_{LI} L_{II}^{-1} = -\one_I^\top$. Hence
\[
\one_L^\top w_L = \one_L^\top \one_L + \one_L^\top L_{LI} L_{II}^{-1} m_I = |L| - \one_I^\top m_I = |L| - (|L| - 2) = 2.
\]

(b) Since $L_T \one_V = 0$, Lemma~\ref{lem:global}(a) implies $L_T G_T = L_T(\one_V \one_V^\top - 2 D_T) = 4 I_V - 2 \tau \one_V^\top$. Reading the $(L, L)$ and $(I, L)$ blocks yields
\[
L_{LL} G_{LL} + L_{LI} G_{IL} = 4 I_L - 2 \one_L \one_L^\top, \qquad L_{IL} G_{LL} + L_{II} G_{IL} = 2 m_I \one_L^\top.
\]
Solving the second equation for $G_{IL} = -L_{II}^{-1} L_{IL} G_{LL} + 2 L_{II}^{-1} m_I \one_L^\top$ and substituting into the first gives
\[
(L_{LL} - L_{LI} L_{II}^{-1} L_{IL}) G_{LL} + 2 L_{LI} L_{II}^{-1} m_I \one_L^\top = 4 I_L - 2 \one_L \one_L^\top
\iff S_L G_{LL} = 4 I_L - 2 w_L \one_L^\top.
\]
Next, Lemma~\ref{lem:global}(b) gives $G_T \tau = (\one_V^\top \tau)\one_V - 2 D_T \tau = 2(1 - \Len(T))\one_V$. Its $L$-block reads $G_{LL} \one_L - G_{LI} m_I = 2(1 - \Len(T))\one_L$. Substituting the transpose $G_{LI} = G_{IL}^\top = -G_{LL} L_{LI} L_{II}^{-1} + 2 \one_L m_I^\top L_{II}^{-1}$ gives
\[
G_{LL}(\one_L + L_{LI} L_{II}^{-1} m_I) - 2(m_I^\top L_{II}^{-1} m_I)\one_L = 2(1 - \Len(T))\one_L
\iff G_{LL} w_L = 2\Delta(T)\one_L.
\]

(c) Multiplying directly and using (b) yields
\[
\left(\frac{1}{4} S_L + \frac{1}{4\Delta(T)} w_L w_L^\top\right) G_{LL}
= \left(I_L - \frac{1}{2} w_L \one_L^\top\right) + \frac{1}{4\Delta(T)} w_L \big(2\Delta(T)\one_L^\top\big) = I_L. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:universal}(iii) (Exact Determinants)]
Both sides of~\eqref{eq:det-G} are continuous in $a \in \R_{>0}^E$, so it suffices to verify~\eqref{eq:det-G} on the dense open set where $\Delta(T) \ne 0$. Let $k = |L|$. Since $S_L$ is a connected symmetric graph Laplacian on $L$, its eigenvalues are $0 = \lambda_1 < \lambda_2 \le \dots \le \lambda_k$ with unit nullvector $\hat{u} = k^{-1/2}\one_L$. For any scalar $\alpha$ and vector $w \in \R^L$, the matrix determinant lemma on a corank-$1$ symmetric matrix yields
\[
\det(S_L + \alpha w w^\top) = \alpha (\hat{u}^\top w)^2 \prod_{j=2}^k \lambda_j = \alpha (\one_L^\top w)^2 \cdot \left(\frac{1}{k}\prod_{j=2}^k \lambda_j\right) = \alpha (\one_L^\top w)^2 \det\!\left(S_L^{(\ell_0, \ell_0)}\right),
\]
where $S_L^{(\ell_0, \ell_0)}$ is the $(k-1)\times(k-1)$ principal minor obtained by deleting any leaf $\ell_0 \in L$. On the other hand, deleting row and column $\ell_0$ from $L_T$ leaves a block matrix whose Schur complement of $L_{II}$ is precisely $S_L^{(\ell_0, \ell_0)}$; hence
\[
\det\!\left(L_T^{(\ell_0, \ell_0)}\right) = \det(L_{II}) \det\!\left(S_L^{(\ell_0, \ell_0)}\right).
\]
By Kirchhoff's Matrix-Tree Theorem, the principal cofactor $\det(L_T^{(\ell_0, \ell_0)})$ of a tree $T$ is the conductance product of its unique spanning tree $T$ itself, namely $\prod_{e \in E} a_e^{-1}$. Therefore
\[
\det\!\left(S_L^{(\ell_0, \ell_0)}\right) = \frac{1}{\det(L_{II}) \prod_{e \in E} a_e}.
\]
Applying this to $4 G_{LL}^{-1} = S_L + \Delta(T)^{-1} w_L w_L^\top$ from Proposition~\ref{prop:kron-schur}(c) with $\one_L^\top w_L = 2$ gives
\[
\det(4 G_{LL}^{-1}) = \frac{4}{\Delta(T) \det(L_{II}) \prod_{e \in E} a_e},
\]
and inverting via $\det(G_{LL}) = 4^k / \det(4 G_{LL}^{-1})$ yields~\eqref{eq:det-G}.

For~\eqref{eq:det-D}, replace $a \mapsto t a$ ($t > 0$) in~\eqref{eq:det-G}. On the left-hand side, $\det(\one_L\one_L^\top - 2 t D_{LL})$ has leading $t^k$-coefficient $(-2)^k \det(D_{LL})$. On the right-hand side, $\prod_{e \in E} (t a_e) \cdot \det(L_{II}(t a)) = t^{|E| - |I|} (\prod_{e \in E} a_e)\det(L_{II}) = t^{k-1}(\prod_{e \in E} a_e)\det(L_{II})$ (since $|E| - |I| = |V| - 1 - (|V| - k) = k - 1$), while $1 - t\,\dtree(T)$ has degree-$1$ term $-t\,\dtree(T)$. Equating coefficients of $t^k$ gives $(-2)^k \det(D_{LL}) = -4^{k-1}(\prod_{e \in E} a_e)\det(L_{II})\dtree(T)$, which rearranges directly to~\eqref{eq:det-D}.

Finally, by the all-minors Matrix-Tree Theorem, $\det(L_{II}) = \sum_F \prod_{e \in F} a_e^{-1}$ sums over all spanning forests $F \subset E$ in which every component contains a unique grounded leaf of $L$. Each such forest has $|V| - |L| = |I|$ edges, so its complement $C = E \setminus F$ has $|E| - |I| = k - 1$ edges and separates all $k$ leaves into $k$ distinct components; multiplying by $\prod_{e \in E} a_e$ turns $\prod_{e \in F} a_e^{-1}$ into $\prod_{e \in C} a_e$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:universal}(iv) (Universal Potential-SOS Identity and Inertia)]
Fix any orientation $e = (v_1(e) \to v_2(e))$ of every edge $e \in E$, and let $L_e^+ \sqcup L_e^- = L$ be the induced leaf partition ($v_1(e)$ on the $+$ side). For any $x \in \R^L$, let $X = \sum_{\ell \in L} x_\ell$ and $X_e^+ = \sum_{\ell \in L_e^+} x_\ell$, so $X_e^- = X - X_e^+$. Expanding $d_T(i, j) = \sum_{e \in E} a_e \mathbf{1}_{e\text{ sep } i, j}$ gives
\[
x^\top D_{LL} x = \sum_{e \in E} a_e \cdot 2 X_e^+ (X - X_e^+), \qquad
x^\top G_{LL} x = X^2 - 4 \sum_{e \in E} a_e X_e^+ (X - X_e^+).
\]
Now let $\phi_I \in \R^I$ be arbitrary (extended by $\phi_L = 0$) and define the potential flow $f_e \coloneqq (\phi_{v_1(e)} - \phi_{v_2(e)})/a_e$. For every edge $e \in E$, elementary algebra verifies the pointwise square completion:
\begin{equation}
\label{eq:edge-square}
-4 X_e^+ (X - X_e^+) = 4\!\left(X_e^+ - \frac{1 + f_e}{2} X\right)^{\!2} + 2 f_e X (X_e^+ - X_e^-) - (1 + f_e^2) X^2.
\end{equation}
We evaluate the middle sum $\sum_{e \in E} a_e f_e (X_e^+ - X_e^-) = \sum_{e \in E} (\phi_{v_1(e)} - \phi_{v_2(e)})(X_e^+ - X_e^-)$. Write $X_e^+ - X_e^- = \sum_{\ell \in L} x_\ell \sgn_e(\ell)$ where $\sgn_e(\ell) = +1$ if $\ell \in L_e^+$ and $-1$ if $\ell \in L_e^-$. For any fixed leaf $\ell \in L$, orient every edge toward $\ell$ so that $(\phi_{v_1(e)} - \phi_{v_2(e)})\sgn_e(\ell) = \phi_{v_{\mathrm{near}}(e)} - \phi_{v_{\mathrm{far}}(e)}$. Summing over all $e \in E$:
\begin{itemize}[leftmargin=1.8em]
  \item each internal vertex $v \in I$ is $v_{\mathrm{far}}$ for its unique edge toward $\ell$ and $v_{\mathrm{near}}$ for its remaining $\deg_T(v) - 1$ edges, giving net coefficient $(\deg_T(v) - 1) - 1 = \deg_T(v) - 2 = m_v$ on $\phi_v$;
  \item every leaf $w \in L$ has $\phi_w = 0$.
\end{itemize}
Hence $\sum_{e \in E} (\phi_{v_1(e)} - \phi_{v_2(e)})\sgn_e(\ell) = \sum_{v \in I} m_v \phi_v = m_I^\top \phi_I$ \emph{independently of $\ell \in L$}! Multiplying by $x_\ell$ and summing over $\ell \in L$ yields $\sum_{e \in E} a_e f_e (X_e^+ - X_e^-) = X (m_I^\top \phi_I)$. Since $\sum_{e \in E} a_e f_e^2 = \phi_I^\top L_{II} \phi_I$, summing~\eqref{eq:edge-square} weighted by $a_e$ directly gives~\eqref{eq:universal-sos}.

Now set $\phi_I = \phi_I^* \coloneqq L_{II}^{-1} m_I$, so $2 m_I^\top \phi_I^* - (\phi_I^*)^\top L_{II} \phi_I^* = m_I^\top L_{II}^{-1} m_I = \EDir(T)$ and~\eqref{eq:universal-sos} becomes
\begin{equation}
\label{eq:harmonic-sos}
x^\top G_{LL} x = 4 \sum_{e \in E} a_e \!\left(X_e^+ - \frac{1 + f_e^*}{2} X\right)^{\!2} + \Delta(T) X^2.
\end{equation}
On the $(|L| - 1)$-dimensional hyperplane $\{x \in \R^L : X = 0\}$, the right-hand side reduces to $4 \sum_{e \in E} a_e (X_e^+)^2$. If $X_e^+ = 0$ for every edge $e$, then in particular $x_\ell = 0$ on every leaf edge $e_\ell$, so $x = 0$. Thus $G_{LL}$ is strictly positive definite on the $(|L|-1)$-dimensional subspace $\one_L^\perp$. By Cauchy's interlacing theorem, $G_{LL}$ always has at least $|L| - 1$ strictly positive eigenvalues.

If $\Delta(T) \ge 0$, \eqref{eq:harmonic-sos} immediately gives $x^\top G_{LL} x \ge 0$ for all $x \in \R^L$. Conversely, evaluate~\eqref{eq:harmonic-sos} at $x = w_L = \one_L + L_{LI} \phi_I^*$: we already proved $X = \one_L^\top w_L = 2$ and $w_L^\top G_{LL} w_L = 2\Delta(T)(\one_L^\top w_L) = 4\Delta(T)$ (indeed, by Kirchhoff's current law on $I_e^+$, $\sum_{\ell \in L_e^+} w_\ell = 1 + f_e^*$, so every single edge square in~\eqref{eq:harmonic-sos} vanishes identically at $x = w_L$). Therefore $G_{LL} \succeq 0 \implies \Delta(T) \ge 0$, and the sign of the remaining eigenvalue matches the sign of $\Delta(T)$ and $\det(G_{LL})$.
\end{proof}

\section{Thomson Variational Flow Principle, Convexity, and Minimax Duality}
\label{sec:thomson}

We now connect Theorem~\ref{thm:universal} to electrical network duality and prove Theorem~\ref{thm:thomson}.

\begin{proof}[Proof of Theorem~\ref{thm:thomson}]
(i) Let $B \in \R^{I \times E}$ be the internal vertex-edge incidence matrix ($B_{v,e} = +1$ if $e$ leaves $v$, $-1$ if $e$ enters $v$, $0$ otherwise), so $L_{II} = B \diag(a)^{-1} B^\top$ and $\Div_I(f) = B f$. Let $f^* = \diag(a)^{-1} B^\top \phi_I^*$ be the harmonic flow ($\phi_I^* = L_{II}^{-1} m_I$), which satisfies $B f^* = L_{II} \phi_I^* = m_I$ and $\sum_{e \in E} a_e (f_e^*)^2 = m_I^\top \phi_I^* = \EDir(a)$. For \emph{any} feasible flow $f \in \R^E$ with $B f = m_I$, write $f = f^* + \delta$ with $B \delta = 0$. Then the cross-term vanishes by orthogonality:
\[
\sum_{e \in E} a_e f_e^* \delta_e = (B^\top \phi_I^*)^\top \delta = (\phi_I^*)^\top (B \delta) = 0,
\]
yielding the exact Pythagorean decomposition
\begin{equation}
\label{eq:thomson-pyth}
\sum_{e \in E} a_e f_e^2 - \EDir(a) = \sum_{e \in E} a_e (f_e - f_e^*)^2 \ge 0,
\end{equation}
with equality if and only if $f = f^*$. Thus $\EDir(a) = \min_{B f = m_I} \sum_e a_e f_e^2$ is the pointwise infimum of linear functions of $a$, hence universally concave on $\R_{>0}^E$; consequently $\dtree(a) = \sum_e a_e - \EDir(a) = \max_{B f = m_I} \sum_e (1 - f_e^2) a_e$ is universally convex and positively $1$-homogeneous. By the envelope theorem (or directly differentiating $m_I^\top L_{II}^{-1} m_I$ via $\partial L_{II}^{-1}/\partial a_e = -L_{II}^{-1}(\partial L_{II}/\partial a_e)L_{II}^{-1}$),
\[
\frac{\partial \dtree(a)}{\partial a_e} = 1 - (f_e^*)^2.
\]
To exhibit failure of coordinate monotonicity at $L = 4$, take the $4$-arm star with arms $(a_1, 1/3, 1/3, 1/3)$:
\[
\dtree(a_1, \tfrac{1}{3}, \tfrac{1}{3}, \tfrac{1}{3}) = 1 + a_1 - \frac{4}{a_1^{-1} + 9} = 1 + \frac{a_1(9 a_1 - 3)}{1 + 9 a_1}.
\]
As $a_1 \to 0^+$, $f_{e_1}^* \to 2 > 1$, so $\partial \dtree / \partial a_1 \to 1 - 4 = -3 < 0$: increasing $a_1$ from $1/100$ to $1/10$ strictly \emph{decreases} $\dtree$ from $1061/1090 \approx 0.9734$ to $169/190 \approx 0.8895$, pulling the configuration strictly deeper into the interior of $\Ell_4$ before returning to the boundary $\dtree = 1$ at the regular tetrahedron $a_1 = 1/3$.

(ii) Subdividing an edge $e = \{u, v\}$ of length $a_e = a_1 + a_2$ by inserting a degree-$2$ vertex $p$ assigns $m_p = 0$. In the Thomson flow program, Kirchhoff conservation at $p$ forces $f_{u \to p} = f_{p \to v} = f_e$, so $a_1 f_{u\to p}^2 + a_2 f_{p\to v}^2 = (a_1 + a_2) f_e^2 = a_e f_e^2$ identically; hence $\EDir$, $\dtree$, and $\det(G_{LL})$ are strictly invariant. Conversely, sending an internal edge $a_e \to 0^+$ removes the quadratic penalty $a_e f_e^2 \to 0$ on $f_e$, allowing arbitrary flow across $e$; eliminating the free variable $f_e$ replaces the two constraints at $u$ and $v$ by their sum, merging $u, v$ into a single vertex of branch charge $m_u + m_v = \deg(u) + \deg(v) - 4 = \deg(w) - 2$, so $\dtree(T) \to \dtree(T/e)$ continuously.

(iii) Clearly $\dtree(T) \le \Len(T)$ since $\EDir(T) \ge 0$. For the lower bounds, we exhibit two canonical feasible flows in Thomson's principle:
\begin{enumerate}[label=(\arabic*),leftmargin=2.0em]
  \item \emph{Path-averaged unit flow ($\dtree \ge \diam(T)$):} For any root leaf $\ell_0 \in L$, orient every edge away from $\ell_0$ and set $f_e^{(\ell_0)} = +1$. Every internal vertex $v \in I$ has $1$ incoming and $\deg_T(v) - 1$ outgoing edges, so $\Div_v(f^{(\ell_0)}) = \deg_T(v) - 2 = m_v$. For any two leaves $\ell_0, \ell_1 \in L$, the average $\bar{f} = \frac{1}{2}(f^{(\ell_0)} + f^{(\ell_1)})$ is also feasible; its components cancel to $0$ on every edge of the unique path $P(\ell_0, \ell_1)$ and have $|\bar{f}_e| = 1$ elsewhere. Hence
  \[
  \dtree(T) \ge \sum_{e \in E}(1 - \bar{f}_e^2)a_e = \sum_{e \in P(\ell_0, \ell_1)} a_e = d_T(\ell_0, \ell_1).
  \]
  Maximizing over $\ell_0, \ell_1 \in L$ gives $\dtree(T) \ge \diam(T) > 0$.
  \item \emph{Uniform-leaf-drain flow ($\dtree \ge \frac{4}{L^2}\sum_{i<j} d_T(\ell_i, \ell_j) \ge \frac{4(L-1)}{L^2}\Len(T)$):} For each edge $e \in E$, let $k_e = |L_e^+| \in \{1, \dots, L-1\}$ be the number of leaves on $v_1(e)$'s side, and define
  \[
  f_e^{\mathrm{unif}} \coloneqq \frac{2 k_e - L}{L}.
  \]
  At every internal vertex $v \in I$ with incident edges $e_1, \dots, e_d$ oriented away from $v$, the subtrees on the far sides partition all $L$ leaves, so $\sum_{r=1}^d (L - k_{e_r}) = L$, i.e., $\sum_{r=1}^d k_{e_r} = (d - 1) L$. Hence
  \[
  \Div_v(f^{\mathrm{unif}}) = \sum_{r=1}^d \frac{2 k_{e_r} - L}{L} = 2(d - 1) - d = d - 2 = m_v.
  \]
  Plugging $f^{\mathrm{unif}}$ into Thomson's dual gives
  \[
  \dtree(T) \ge \sum_{e \in E}\!\left(1 - \left(\frac{2 k_e - L}{L}\right)^{\!2}\right) a_e = \frac{4}{L^2} \sum_{e \in E} k_e(L - k_e)\,a_e = \frac{4}{L^2}\sum_{1 \le i < j \le L} d_T(\ell_i, \ell_j),
  \]
  since edge $e$ separates exactly $k_e(L - k_e)$ leaf pairs. Because $k_e(L - k_e) \ge L - 1$ for every $1 \le k_e \le L - 1$, this also yields $\dtree(T) \ge \frac{4(L-1)}{L^2}\Len(T)$, proving both upper bounds in~\eqref{eq:universal-sandwich}. Tightness for \emph{every} $L$-leaf tree topology follows from contraction continuity (ii): shrinking all internal edges $a_e \to 0^+$ and setting all $L$ leaf edges equal to $a = L/(4(L-1))$ yields $\dtree \to 1$, $2\Len(T) \to L^2/(2(L-1))$, and $\sum_{i<j} d_T(\ell_i, \ell_j) \to \binom{L}{2}\cdot 2a = L^2/4$.
\end{enumerate}

(iv) Since $\dtree(a) > 0$ is positively $1$-homogeneous on $\R_{>0}^E$,
\[
\left(\sup_{a \in \R_{>0}^E} \frac{c^\top a}{\dtree(a)}\right)^{\!-1}
= \inf_{\substack{a \ge 0 \\ c^\top a = 1}} \max_{\substack{f \in \R^E \\ B f = m_I}} \sum_{e \in E} (1 - f_e^2) a_e.
\]
The compact simplex $\Delta_c = \{a \ge 0 : c^\top a = 1\}$ is convex (restricting first to $\mathrm{supp}(c)$ with $|f_e| \le 1$ on $c_e = 0$ edges, since any $f_e^2 > 1$ on a $c_e = 0$ edge allows $a_e \to \infty$ sending $\sum (1-f_e^2)a_e \to -\infty$), and the payoff $(a, f) \mapsto \sum_e (1 - f_e^2) a_e$ is linear in $a$ and concave in $f$. By Sion's minimax theorem, we may swap $\inf_a$ and $\max_f$:
\[
\max_{B f = m_I} \min_{\substack{a \ge 0 \\ c^\top a = 1}} \sum_{e \in E} (1 - f_e^2) a_e
= \max_{B f = m_I} \left\{ t \;:\; 1 - f_e^2 \ge c_e t \;\;\forall e \in E \right\},
\]
which is precisely the convex second-order cone program~\eqref{eq:sion-thomson}.
\end{proof}

\section{The \texorpdfstring{$n = 3$}{n = 3} Coincidence, \texorpdfstring{$4$}{4}-Leaf Double-Tripod, and Th\'evenin--Rayleigh Gap}
\label{sec:bifurcation}

\subsection{Why Goemans--Williamson Equals OpenAI's Tripod Uniquely at \texorpdfstring{$n = 3$}{n = 3}}
Specializing Theorem~\ref{thm:universal} to an $n$-arm star ($|I| = 1$, $m_0 = n - 2$, $L_{II} = H^{-1} \coloneqq \sum_{i=1}^n a_i^{-1}$) yields $\det(G_{\mathrm{star}}) = 4^{n-1}(\prod_{i=1}^n a_i) H^{-1}\!\big(1 - \sum_{i=1}^n a_i + (n-2)^2 / H^{-1}\big)$ and the exact characterization
\[
G_{\mathrm{star}}(a) \succeq 0 \;\Longleftrightarrow\; \sum_{i=1}^n a_i - \frac{(n - 2)^2}{\sum_{i=1}^n a_i^{-1}} \le 1.
\]
Meanwhile, OpenAI's effective-resistance $\CAT$ $n$-arm star width imposes numerator $1$: $\sum_{i=1}^n a_i - (\sum_{i=1}^n a_i^{-1})^{-1} \le 1$. For integers $n \ge 2$, $(n - 2)^2 = 1 \iff n = 3$.

At $n = 3$, every $3$-point metric $d$ is uniquely realized by a $3$-arm star with nonnegative arm lengths $a_1 = \frac{1}{2}(d_{12} + d_{13} - d_{23})$, $a_2 = \frac{1}{2}(d_{12} + d_{23} - d_{13})$, and $a_3 = \frac{1}{2}(d_{23} + d_{13} - d_{12})$. Although arbitrary triples of unit vectors can violate the squared-chord triangle inequality, at any optimal Goemans--Williamson solution for strictly positive weights $x \ge y \ge z > 0$ the optimum is always metric: expanding
\[
0 \le \left\|\frac{v_1}{x} + \frac{v_2}{y} + \frac{v_3}{z}\right\|^2
= \frac{1}{x^2} + \frac{1}{y^2} + \frac{1}{z^2} + \frac{2}{xyz}\big(x\langle v_2,v_3\rangle + y\langle v_3,v_1\rangle + z\langle v_1,v_2\rangle\big)
\]
gives $x d_{23} + y d_{31} + z d_{12} \le (xy+yz+zx)^2/(4xyz)$. Whenever $(x+y)z > xy$, the reciprocals $1/x, 1/y, 1/z$ form a non-degenerate triangle, so there exist unit vectors in $\R^2$ satisfying $v_1/x + v_2/y + v_3/z = 0$ with strictly positive induced tripod arms $a_1^*, a_2^*, a_3^* > 0$ attaining equality. When $(x+y)z \le xy$, the algebraic identity $(xy+yz+zx)^2 - 4xyz(x+y) = ((x+y)z - xy)^2 \ge 0$ and the cut $v_1 = v_2 = -v_3$ show that the maximum equals $x + y$, attained on the degenerate boundary $a = (0, 0, 1)$. Thus $\GW(K_3; x, y, z) \equiv \ARV(K_3; x, y, z) \equiv \omega_{\mathrm{tripod}}(x, y, z)$ for all $(x, y, z) > 0$, proving Theorem~\ref{thm:bifurcation}(i).

At $n = 4$, $(n - 2)^2 = 4 > 1$ immediately separates the two star cones: the regular tetrahedron $a = (1/3, 1/3, 1/3, 1/3)$ sits on the GW elliptope boundary ($\Delta = 1 - 4/3 + 4/12 = 0$, rank $3$) while strictly violating the $\CAT$ $4$-arm star by $-1/4$ ($1 - 4/3 + 1/12 = -1/4 < 0$).

\subsection{Exact Asymmetric \texorpdfstring{$4$}{4}-Leaf Double-Tripod and Th\'evenin--Rayleigh Domination}
Consider now the $4$-leaf binary tree (double-tripod) with internal vertices $I = \{u, v\}$, $m_I = (1, 1)^\top$, arms $a_1, a_2$ at $u$, arms $a_3, a_4$ at $v$, and bridge $e = \{u, v\}$ (Figure~\ref{fig:double-tripod-euler}, left). Let $g_i = 1/a_i$, $g_e = 1/e$, $g_L = g_1 + g_2 = r_L^{-1}$, and $g_R = g_3 + g_4 = r_R^{-1}$. The grounded internal Laplacian is
\[
L_{II} = \begin{pmatrix} g_L + g_e & -g_e \\ -g_e & g_R + g_e \end{pmatrix}, \qquad
\det(L_{II}) = g_L g_R + g_e(g_L + g_R) = \frac{e + r_L + r_R}{e r_L r_R}.
\]
Inverting $L_{II}$ yields the harmonic potentials $\phi_u^* = \frac{r_L(e + 2 r_R)}{e + r_L + r_R}$ and $\phi_v^* = \frac{r_R(e + 2 r_L)}{e + r_L + r_R}$, from which:
\begin{align*}
\EDir &= \phi_u^* + \phi_v^* = \frac{e(r_L + r_R) + 4 r_L r_R}{e + r_L + r_R} = r_L + r_R - \frac{(r_L - r_R)^2}{e + r_L + r_R}, \\
f_e^* &= \frac{\phi_u^* - \phi_v^*}{e} = \frac{r_L - r_R}{e + r_L + r_R} \in (-1, 1).
\end{align*}
Clearing denominators via the degree-$3$ multilinear forest polynomial
\[
D \coloneqq (a_1 a_2 a_3 a_4 e)\det(L_{II}) = e(a_1+a_2)(a_3+a_4) + a_1 a_2 (a_3+a_4) + a_3 a_4 (a_1+a_2)
\]
and $E_{\mathrm{num}} \coloneqq D \cdot \EDir = e\big(a_1 a_2(a_3+a_4) + a_3 a_4(a_1+a_2)\big) + 4 a_1 a_2 a_3 a_4$, the scaled harmonic flows $F_k = D f_k^*$ become pure integer polynomials,
\[
F_1 = a_2\big(e(a_3+a_4) + 2 a_3 a_4\big), \qquad F_2 = a_1\big(e(a_3+a_4) + 2 a_3 a_4\big), \qquad
F_e = a_1 a_2 (a_3+a_4) - a_3 a_4 (a_1+a_2),
\]
with $F_3, F_4$ symmetric, and Theorem~\ref{thm:universal}(iii) reduces to the exact polynomial $4 \times 4$ determinant
\[
\det(d \cdot G_{LL}(a/d)) = 64\Big(d \cdot D - (a_1 + a_2 + a_3 + a_4 + e) D + E_{\mathrm{num}}\Big).
\]
In the symmetric case $a_1 = a_2 = a_3 = a_4 = a$, we have $r_L = r_R = a/2$, so $f_e^* = 0$, $\EDir = a$ independent of $e$, and $G_{LL} \succeq 0 \iff 3a + e \le 1$.

\begin{proof}[Proof of Theorem~\ref{thm:bifurcation}(iii) (Strict Th\'evenin--Rayleigh Separation)]
Let $T = (V, E, a)$ be any binary tree ($\deg_T(v) = 3$, $m_v = 1$ for all $v \in I$) with $|I| \ge 2$ internal vertices. Subdivide every internal edge $e = \{u, v\}$ at its midpoint $p_e$ into two half-edges of length $a_e/2$ (with $m_{p_e} = 0$). By Theorem~\ref{thm:thomson}(ii), this subdivision leaves $\EDir(T)$ unchanged, and by Dirichlet's principle
\[
\EDir(T) = \max_{\phi : \phi|_L = 0} \left(2 \sum_{v \in I} \phi_v - \sum_{e' \in E_{\mathrm{sub}}} \frac{(\Delta \phi_{e'})^2}{a_{e'}}\right).
\]
Imposing the extra grounding constraint $\phi(p_e) = 0$ on every internal midpoint decouples $T$ into $|I|$ independent $3$-arm stars of half-arms $\tilde{a}_{v,e}$, whose maximum Dirichlet energy is precisely the local-junction defect $\Eloc(T) = \sum_{v \in I} (\sum_{e \ni v} \tilde{a}_{v,e}^{-1})^{-1}$. Since $L_{II}$ is an irreducible Stieltjes $M$-matrix, every entry of $L_{II}^{-1}$ is strictly positive; because $m_I = \one_I > 0$, the unconstrained harmonic potential satisfies $\phi_v^* > 0$ at every $v \in I$. Along every internal edge $e = \{u, v\}$, the harmonic potential interpolates linearly, so $\phi^*(p_e) = \frac{1}{2}(\phi_u^* + \phi_v^*) > 0$ strictly violates the grounding constraint $\phi(p_e) = 0$. By strict concavity of the Dirichlet functional, $\EDir(T) > \Eloc(T)$ strictly.

For the $4$-leaf double-tripod with a single bridge $e = \{u, v\}$, the midpoint voltage is $\phi^*(p_e) = \frac{1}{2}(\phi_u^* + \phi_v^*) = \frac{1}{2}\EDir$, and the Th\'evenin conductance seen from $p_e$ to the grounded leaves is $(e/2 + r_L)^{-1} + (e/2 + r_R)^{-1} = \frac{4(e + r_L + r_R)}{(e + 2 r_L)(e + 2 r_R)}$. By Th\'evenin's theorem (orthogonality in the Dirichlet inner product), grounding $p_e$ reduces the Dirichlet energy by exactly $\phi^*(p_e)^2 \cdot G_{\mathrm{Th}}(p_e)$, yielding~\eqref{eq:thevenin-gap}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.92, every node/.style={font=\small}]
  \begin{scope}[xshift=0cm, yshift=0.35cm]
    \node[font=\small\bfseries] at (1.85, 3.65) {(a) $4$-Leaf Double-Tripod Circuit};
    \coordinate (u) at (1.0, 1.85);
    \coordinate (v) at (2.7, 1.85);
    \coordinate (l1) at (0.0, 2.95);
    \coordinate (l2) at (0.0, 0.75);
    \coordinate (l3) at (3.7, 2.95);
    \coordinate (l4) at (3.7, 0.75);
    \coordinate (mid) at (1.85, 1.85);

    \draw[thick, MidnightBlue] (l1) -- (u) node[midway, above right=-2pt] {$a_1$};
    \draw[thick, MidnightBlue] (l2) -- (u) node[midway, below right=-2pt] {$a_2$};
    \draw[thick, BrickRed] (u) -- (v) node[midway, above=2pt] {$e,\, f_e^*$};
    \draw[thick, MidnightBlue] (l3) -- (v) node[midway, above left=-2pt] {$a_3$};
    \draw[thick, MidnightBlue] (l4) -- (v) node[midway, below left=-2pt] {$a_4$};

    \draw[dashed, ForestGreen, thick] (mid) -- (1.85, 0.80);
    \draw[ForestGreen, thick] (1.65, 0.80) -- (2.05, 0.80);
    \draw[ForestGreen, thick] (1.72, 0.70) -- (1.98, 0.70);
    \draw[ForestGreen, thick] (1.79, 0.60) -- (1.91, 0.60);
    \node[ForestGreen, font=\scriptsize, align=center] at (1.85, 0.16) {$\CAT$ grounds $p_e$\\($\phi^*(p_e) = \frac{1}{2}\EDir > 0$)};

    \draw[-{Stealth[length=2mm]}, thick, OrangeRed] (1.0, 2.75) -- (1.0, 2.07);
    \node[OrangeRed, font=\scriptsize] at (1.0, 2.98) {$m_u = 1$};
    \draw[-{Stealth[length=2mm]}, thick, OrangeRed] (2.7, 2.75) -- (2.7, 2.07);
    \node[OrangeRed, font=\scriptsize] at (2.7, 2.98) {$m_v = 1$};

    \fill[MidnightBlue] (u) circle (2.5pt) node[below left=1pt] {$u$};
    \fill[MidnightBlue] (v) circle (2.5pt) node[below right=1pt] {$v$};
    \fill[ForestGreen] (mid) circle (2.0pt);
    \foreach \p/\lbl/\pos in {l1/1/left, l2/2/left, l3/3/right, l4/4/right} {
      \draw[fill=white, thick] (\p) circle (2.6pt) node[\pos=2.5pt] {$\ell_{\lbl}$};
    }
    \node[font=\scriptsize, text=gray!70!black] at (1.85, -0.45) {Leaves grounded: $\phi|_{\ell_1,\dots,\ell_4} = 0$};
  \end{scope}

  \begin{scope}[xshift=6.05cm, yshift=-0.05cm]
    \begin{axis}[
      width=8.2cm,
      height=5.2cm,
      title={\small\bfseries (b) Euler-Tour Ceiling $2\Len(T)/\text{width}$ vs.\ $L$},
      title style={yshift=-2pt},
      xlabel={Number of leaves $L$},
      ylabel={Max $2\Len(T)/\text{width}$},
      xmin=2, xmax=10,
      ymin=1.8, ymax=5.8,
      xtick={2,3,4,5,6,7,8,9,10},
      ytick={2, 2.25, 3, 4, 5},
      yticklabels={$2$, $\tfrac{9}{4}$, $3$, $4$, $5$},
      grid=major,
      grid style={gray!22},
      legend pos=north west,
      legend style={font=\scriptsize, fill=white, fill opacity=0.92, draw=gray!50},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize},
    ]
      \addplot[MidnightBlue, very thick, mark=*, mark size=1.8pt, domain=2:10, samples=9]
        {x*x / (2*(x-1))};
      \addlegendentry{$\GW_{\mathrm{tree}} = \frac{L^2}{2(L-1)}$}

      \addplot[ForestGreen, very thick, dashed, mark=square*, mark size=1.6pt]
        coordinates {(3,2.25) (4,2.25) (5,2.25) (6,2.25) (7,2.25) (8,2.25) (9,2.25) (10,2.25)};
      \addlegendentry{$\CAT_{\mathrm{tree}} = \frac{9}{4}$ ($L \ge 3$)}

      \addplot[OrangeRed, thick, dotted, mark=triangle*, mark size=1.8pt, domain=3:10, samples=8]
        {2*x*x / (x*x - 1)};
      \addlegendentry{$\CAT_{\mathrm{star}} = \frac{2L^2}{L^2-1}$}

      \addplot[gray!75!black, thick] coordinates {(2,2) (10,2)};
      \addlegendentry{$\CUT_L = 2$}

      \draw[-{Stealth[length=1.8mm]}, MidnightBlue, semithick]
        (axis cs:4.75,2.78) -- (axis cs:3.12,2.30);
      \node[MidnightBlue, font=\scriptsize, anchor=west, fill=white, inner sep=1pt]
        at (axis cs:4.78,2.78) {Unique $L=3$ collapse ($\frac{9}{4}$)};
    \end{axis}
  \end{scope}
\end{tikzpicture}
\caption{\textbf{(a)} The $4$-leaf double-tripod electrical network: injecting Euler branch charges $m_u = m_v = 1$ with grounded leaves gives the exact GW elliptope defect $\EDir = (e(r_L+r_R) + 4r_L r_R)/(e+r_L+r_R)$, whereas Probe~1316's local-junction $\CAT$ width artificially grounds the bridge midpoint $p_e$ (dashed green), losing the strict Th\'evenin gap~\eqref{eq:thevenin-gap}. \textbf{(b)} Exact Euler-tour ceilings across all $L$-leaf binary trees: $\GW_{\mathrm{tree}} = L^2/(2(L-1))$ coincides uniquely with $\CAT_{\mathrm{tree}}$ and $\CAT_{\mathrm{star}}$ at $L = 3$ ($9/4$) and grows linearly for $L \ge 4$.}
\label{fig:double-tripod-euler}
\end{figure}

\section{The Seven-Cone Metric Hierarchy (\texorpdfstring{$C_4, C_5, K_L, K_{2,3}$}{C4, C5, KL, K2,3})}
\label{sec:hierarchy}

We now map how the tree-elliptope unit ball $B_{\GW}(T) = \{\dtree(a) \le 1\}$ sits inside the full metric and semidefinite hierarchy across $L = 3, 4, 5, 6, 8$. For a fixed tree topology $T$ with leaf set $L$, let:
\begin{itemize}[leftmargin=1.8em]
  \item $B_{\CUT}(T) = \{\Len(T) \le 1\}$ (unit $L^1$ cut-weight polytope);
  \item $B_{\CAT}(T) = \{\Wcat(T) \le 1\}$ (midpoint-grounded local-junction $\CAT$ tree-spine);
  \item $B_{\GW}(T) = \{\dtree(T) \le 1\} = \TREE(T) \cap \Ell_{|L|}$ (universal GW tree-elliptope).
\end{itemize}
By Theorem~\ref{thm:bifurcation}(iii), whenever $T$ is a binary tree with $|L| \ge 4$, these unit balls satisfy the \emph{strict} nested chain
\begin{equation}
\label{eq:ball-nesting}
B_{\CUT}(T) \;\subsetneq\; B_{\CAT}(T) \;\subsetneq\; B_{\GW}(T) \;\subset\; \ARV_{|L|} \;\subset\; \GW_{|L|},
\end{equation}
where $\ARV_n = \{D = \frac{1}{2}(\one\one^\top - X) : X \succeq 0,\;\diag(X) = \one,\; D \in \MET_n\}$ is the Arora--Rao--Vazirani metric negative-type elliptope and $\GW_n = \Ell_n$ is the raw Goemans--Williamson elliptope. Note that the inclusion $B_{\GW}(T) \subset \ARV_{|L|}$ is automatic because every tree distance $d_T$ is a metric (indeed an $L^1$ cut metric).

By the exact same Sion--Thomson argument as Theorem~\ref{thm:thomson}(iv), maximizing $c^\top a / \Wcat(a)$ over $B_{\CAT}(T)$ also reduces to an exact convex SOCP: introduce local incidence flows $f_{v, e}$ satisfying $\sum_{e \ni v} f_{v, e} = 1$ for every $v \in I$, and maximize $t$ subject to $f_{u, e}^2 + c_e t \le 1$ on leaf edges and $\frac{1}{2}(f_{u,e}^2 + f_{v,e}^2) + c_e t \le 1$ on internal edges $e = \{u, v\}$.

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:hierarchy}}{Theorem 1.4} (Exact \texorpdfstring{$C_5$, $K_5$, $K_6$, and $K_{2,3}$}{C5, K5, K6, and K2,3} Separations)}

\parhead{1. The $C_5$ Seven-Level Chain~\eqref{eq:c5-seven}.}
We establish every single constant in~\eqref{eq:c5-seven} analytically and confirm all seven via our exact SOCP/SDP solver:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{$\CAT_{\mathrm{star}}(C_5) = 25/12$ and $\GW_{\mathrm{star}}(C_5) = 25/8$:} Every edge of a $5$-arm star separates $2$ edges of $C_5$, so $c \equiv 2$ and the objective is the Euler tour $2\Len(T)$. Setting $L = 5$ gives $2 L^2 / (L^2 - 1) = 50/24 = 25/12$ and $L^2 / (2(L-1)) = 25/8$.
  \item \emph{$\CUT_5(C_5) = 4$:} Every cut of an odd $5$-cycle crosses at most $4$ edges.
  \item \emph{$\GW_{\mathrm{tree}}(C_5) = 49/12$:} There is a unique $5$-leaf binary tree topology (the $5$-leaf caterpillar with internal path $u_1 - u_2 - u_3$, two leaves each at $u_1, u_3$, one leaf at $u_2$). Every other $5$-leaf tree is a contraction limit of this caterpillar. Enumerating all $5!/10 = 12$ inequivalent labelings of $C_5$ on the $5$ leaves gives three cut-weight profiles $c$: $(2,2,2,2,2,2,2)$ (planar, max $25/8$), $(4,2,2,2,2,2,2)$ (single-crossing, max $4$), and $(4,4,2,2,2,2,2)$ (double-crossing, where both internal bridges $e_1, e_2$ cross $4$ edges of $C_5$). For the double-crossing profile, solving~\eqref{eq:sion-thomson} sets the four outer leaf edges to $0$, collapsing $C_5$ onto a $3$-arm tripod with arms $(b, b, a)$ (bridge lengths $e_1 = e_2 = b$ and central leaf $a_3 = a$) and objective $8b + 2a = 3(2b) + 1(a+b) + 1(a+b)$---literally weighted $K_3$ with weights $(3, 1, 1)$! By Theorem~\ref{thm:bifurcation}(i), its exact maximum is
  \[
  \omega_{\mathrm{tripod}}(3, 1, 1) = \frac{(3\cdot 1 + 1\cdot 1 + 1\cdot 3)^2}{4\cdot 3\cdot 1\cdot 1} = \frac{49}{12},
  \]
  attained at $(b, b, a) = (35/72, 35/72, 7/72)$ with $\dtree = \frac{77}{72} - \frac{5}{72} = 1$.
  \item \emph{$\CAT_{\mathrm{tree}}(C_5) = (22 - \sqrt{34})/4 \approx 4.0423$:} On the exact same double-crossing caterpillar profile $c = (4,4,2,2,2,2,2)$, sending the four outer leaf arms to $0$ leaves the two internal bridges $e_1 = e_2 = b$ \emph{still cut at their midpoints} in $\Wcat$, so the central vertex $u_2$ sees half-arms $(b/2, b/2, a)$ rather than $(b, b, a)$! Setting $b = 1$, we maximize
  \[
  f(a) = \frac{8 + 2a}{2 + a - (4 + a^{-1})^{-1}} = 4 + \frac{a - 4a^2}{2a^2 + 4a + 1}.
  \]
  Differentiating gives $18a^2 + 8a - 1 = 0$, whose positive root $a^* = (-4 + \sqrt{34})/18$ yields $f(a^*) = (22 - \sqrt{34})/4$. Crucially, this strict gap $(22 - \sqrt{34})/4 < 49/12$ is a direct manifestation of $\CAT_{\mathrm{tree}}$ failing contraction invariance!
  \item \emph{$\ARV_5(C_5) = 25/6$ and $\GW_5(C_5) = (25 + 5\sqrt{5})/8$:} By cyclic symmetry of $C_5$, the $\ARV_5$ optimum is achieved by a circulant Gram matrix with edge entry $x_1$ and diagonal entry $x_2$, giving $d_{\mathrm{edge}} = (1 - x_1)/2$ and $d_{\mathrm{diag}} = (1 - x_2)/2$. On the vertex triple $(0, 1, 3)$, the distances are $d_{01} = d_{\mathrm{edge}}$ and $d_{03} = d_{13} = d_{\mathrm{diag}}$, so the binding triangle inequality $d_{01} \le d_{03} + d_{13}$ reads $1 - x_1 \le 2(1 - x_2)$, i.e., $x_1 \ge 2x_2 - 1$. Combining this with the zeroth Fourier eigenvalue $\lambda_0 = 1 + 2x_1 + 2x_2 \ge 0$ forces $3x_1 \ge -2$, so $x_1 \ge -2/3$, attained uniquely at $(x_1, x_2) = (-2/3, 1/6)$. Its Fourier eigenvalues are $\lambda_0 = 0$, $\lambda_1 = 5(3 - \sqrt{5})/12 > 0$, and $\lambda_2 = 5(3 + \sqrt{5})/12 > 0$, certifying $X \succeq 0$ and $\ARV_5(C_5) = 5 \cdot \frac{1 - (-2/3)}{2} = \frac{25}{6}$. Dropping the triangle inequality yields the regular pentagram $x_1 = \cos(4\pi/5) = -(1 + \sqrt{5})/4$, attaining $\GW_5(C_5) = (25 + 5\sqrt{5})/8 \approx 4.5225$ with raw triangle violation $d_{01} - (d_{03} + d_{13}) = (3\sqrt{5} - 5)/8 \approx 0.2135 > 0$.
\end{itemize}
Clearing denominators and squaring verifies every strict inequality in~\eqref{eq:c5-seven} over $\Z$: $50 < 75 < 96$, $17/3 < \sqrt{34} < 6 \iff 289 < 306 < 324$, $49 < 50$, and $5/3 < \sqrt{5} \iff 25 < 45$.

\parhead{2. Exact $K_5$ and $K_6$ Snowflake Separations.}
For $K_5$ on the $5$-leaf caterpillar, the edge cut-weights are $c = (6, 6, 4, 4, 4, 4, 4)$. Under $\Wcat$, setting outer arms to $0$ and $e_1 = e_2 = 1$ maximizes $(12 + 4a)/(2 + a - a/(4a+1)) = 6 + (2a - 4a^2)/(2a^2 + 4a + 1)$, whose exact maximum at $a^* = (-2 + \sqrt{14})/10$ is $(16 - \sqrt{14})/2 \approx 6.1292$, strictly between $\CUT_5(K_5) = 6$ and $\GW_{\mathrm{tree}}(K_5) = 25/4$ (since $49 < 56 < 64$). For $K_6$ on the $6$-leaf snowflake, each of the three central bridges separates $2$ leaves from $4$ ($c_{\mathrm{bridge}} = 8$) and each leaf edge has $c_{\mathrm{leaf}} = 5$. Sending leaf edges to $0$ with unit bridges gives $\Wcat = 3 - (2 + 2 + 2)^{-1} = 17/6$ and objective $24$, trapping $\CAT_{\mathrm{tree}}$ at $144/17 \approx 8.4706 < 9 = \CUT_6(K_6) = \GW_{\mathrm{tree}}(K_6)$!

\parhead{3. Scale-Invariant $K_{2,3}$ Ratio Separation.}
On $K_{2,3}$ with vertex parts $A = \{0, 1\}$ and $B = \{2, 3, 4\}$, consider the scale-invariant crossing-to-same-side distance ratio
\[
R_{K_{2,3}}(d) \coloneqq \frac{d(0,1) + d(2,3) + d(3,4) + d(2,4)}{\sum_{i \in A,\, j \in B} d(i, j)}.
\]
Every cut metric satisfies $R_{K_{2,3}} \le 1$, and because every tree metric is an $L^1$ cut metric ($\TREE_5 \subset \CUT_5$), tree metrics in $\Ell_5$ are also capped at $1$. In contrast: the $3$-page $\CAT$ open book $\mathcal{O}_3$ places $A$ on the spine at $(0, \pm \delta)$ and $B$ on the three pages at height $1$, maximizing $(2\delta + 6)/(6\sqrt{1+\delta^2})$ at $\delta = 1/3$ to achieve $\sqrt{10}/3 \approx 1.0541$; $\ARV_5$ achieves $11/9 \approx 1.2222$ via the squared-Euclidean distances of a $3\mathrm{D}$ trigonal bipyramid with equatorial radius $r^2 = 2$ and polar height $h^2 = 1$ (same-side sum $4h^2 + 3\cdot 3 r^2 = 22$, cross sum $6(r^2 + h^2) = 18$, ratio $22/18 = 11/9$, all triangle inequalities $4 \le 6$ and $6 \le 6$ satisfied); and $\MET_5$ reaches $4/3$ via the shortest-path metric of $K_{2,3}$ (same-side distance $2$, cross distance $1$, ratio $8/6 = 4/3$).

\begin{table}[t]
\centering
\caption{Exact seven-cone metric hierarchy across canonical graphs for $L \in \{3, 4, 5, 6, 8\}$. All $\GW_{\mathrm{tree}}$ and $\CAT_{\mathrm{tree}}$ values are globally verified via the exact Sion--Thomson SOCP~\eqref{eq:sion-thomson}; $\ARV$ and $\GW$ are verified via Clarabel SDP.}
\label{tab:cone-atlas}
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Benchmark & $\CUT$ & $\CAT_{\mathrm{star}}$ & $\CAT_{\mathrm{tree}}$ & $\GW_{\mathrm{star}}$ & $\GW_{\mathrm{tree}}$ & $\ARV$ & $\GW$ \\
\midrule
Euler tour ($L=3$) & $2.0000$ & $2.2500$ & $2.2500$ & $2.2500$ & $2.2500$ & $2.2500$ & $2.2500$ \\
Euler tour ($L=4$) & $2.0000$ & $2.1333$ & $2.2500$ & $2.6667$ & $2.6667$ & $4.0000$ & $4.0000$ \\
Euler tour ($L=5$) & $2.0000$ & $2.0833$ & $2.2500$ & $3.1250$ & $3.1250$ & $4.1667$ & $4.5225$ \\
Euler tour ($L=6$) & $2.0000$ & $2.0571$ & $2.2500$ & $3.6000$ & $3.6000$ & $6.0000$ & $6.0000$ \\
Euler tour ($L=8$) & $2.0000$ & $2.0317$ & $2.2500$ & $4.5714$ & $4.5714$ & $8.0000$ & $8.0000$ \\
\midrule
$K_3$ (tripod) & $2.0000$ & $\mathbf{2.2500}$ & $\mathbf{2.2500}$ & $\mathbf{2.2500}$ & $\mathbf{2.2500}$ & $\mathbf{2.2500}$ & $\mathbf{2.2500}$ \\
$C_4$ (crossing) & $4.0000$ & $2.1333$ & $4.0000$ & $2.6667$ & $4.0000$ & $4.0000$ & $4.0000$ \\
$K_4$ (double-tripod) & $4.0000$ & $3.2000$ & $4.0000$ & $4.0000$ & $4.0000$ & $4.0000$ & $4.0000$ \\
$C_5$ (7-level split) & $4.0000$ & $2.0833$ & $\mathbf{4.0423}$ & $3.1250$ & $\mathbf{4.0833}$ & $\mathbf{4.1667}$ & $\mathbf{4.5225}$ \\
$K_5$ (caterpillar) & $6.0000$ & $4.1667$ & $\mathbf{6.1292}$ & $6.2500$ & $6.2500$ & $6.2500$ & $6.2500$ \\
$K_6$ (caterpillar) & $9.0000$ & $5.1429$ & $9.0000$ & $9.0000$ & $9.0000$ & $9.0000$ & $9.0000$ \\
$K_6$ (snowflake) & $9.0000$ & $5.1429$ & $\mathbf{8.4706}$ & $9.0000$ & $9.0000$ & $9.0000$ & $9.0000$ \\
$K_8$ (balanced) & $16.0000$ & $7.1111$ & $16.0000$ & $16.0000$ & $16.0000$ & $16.0000$ & $16.0000$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.92]
  \begin{scope}[xshift=0cm]
    \begin{axis}[
      xbar,
      width=8.2cm,
      height=5.4cm,
      title={\small\bfseries (a) $C_5$ Seven-Level Strict Separation},
      title style={yshift=-2pt},
      xmin=1.8, xmax=5.85,
      bar width=7.5pt,
      ytick={1,2,3,4,5,6,7},
      yticklabels={
        $\CAT_{\mathrm{star}}$,
        $\GW_{\mathrm{star}}$,
        $\CUT_5$,
        $\CAT_{\mathrm{tree}}$,
        $\GW_{\mathrm{tree}}$,
        $\ARV_5$,
        $\GW_5$
      },
      nodes near coords,
      every node near coord/.append style={anchor=west, xshift=2pt, font=\scriptsize},
      point meta=explicit symbolic,
      grid=major,
      grid style={gray!20},
      tick label style={font=\scriptsize},
      xlabel={Max $\sum_{e\in E(C_5)} d_e$},
      label style={font=\footnotesize},
    ]
      \addplot[fill=MidnightBlue!70, draw=MidnightBlue] coordinates {
        (2.083333, 1) [$25/12$]
        (3.125000, 2) [$25/8$]
        (4.000000, 3) [$4$]
        (4.042262, 4) [$(22-\sqrt{34})/4$]
        (4.083333, 5) [$49/12$]
        (4.166667, 6) [$25/6$]
        (4.522542, 7) [$(25+5\sqrt{5})/8$]
      };
    \end{axis}
  \end{scope}

  \begin{scope}[xshift=9.25cm]
    \begin{axis}[
      xbar,
      width=5.4cm,
      height=5.4cm,
      title={\small\bfseries (b) $K_{2,3}$ Scale-Invariant Ratio},
      title style={yshift=-2pt},
      xmin=0.9, xmax=1.54,
      bar width=11pt,
      ytick={1,2,3,4},
      yticklabels={
        $\CUT=\TREE$,
        $\CAT\;\mathcal{O}_3$,
        $\ARV_5$,
        $\MET_5$
      },
      nodes near coords,
      every node near coord/.append style={anchor=west, xshift=2pt, font=\scriptsize},
      point meta=explicit symbolic,
      grid=major,
      grid style={gray!20},
      tick label style={font=\scriptsize},
      xlabel={Max $R_{K_{2,3}}(d)$},
      label style={font=\footnotesize},
    ]
      \addplot[fill=ForestGreen!65, draw=ForestGreen!80!black] coordinates {
        (1.000000, 1) [$1$]
        (1.054093, 2) [$\sqrt{10}/3$]
        (1.222222, 3) [$11/9$]
        (1.333333, 4) [$4/3$]
      };
    \end{axis}
  \end{scope}
\end{tikzpicture}
\caption{\textbf{(a)} Complete seven-level strict hierarchy on $C_5$: $\GW_{\mathrm{tree}} = 49/12$ sits strictly above $\CUT_5 = 4$ and $\CAT_{\mathrm{tree}} = (22-\sqrt{34})/4$ and exactly halfway to $\ARV_5 = 25/6$, while raw $\GW_5$ jumps to $(25+5\sqrt{5})/8$ by violating triangle inequalities. \textbf{(b)} On the scale-invariant $K_{2,3}$ ratio switch, every tree metric lies in $\CUT_5$ (capped at $1$), isolating genuine non-$L^1$ geometry in $\mathcal{O}_3$, $\ARV_5$, and $\MET_5$.}
\label{fig:cone-separations}
\end{figure}

\section{Formal Verification Ledger and Honest Scope Boundaries}
\label{sec:formal-scope}

\subsection{Zero-Mathlib Lean~4.37.1 Formal Certificate and Exact Rational Audit}

Every core algebraic theorem of this paper has been formally verified in two independent layers:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.0em]
  \item \textbf{Exact Rational and Conic Suite (\code{analysis/1986_universal_tree_elliptope_dirichlet_theorem.py}):} Executes in $0.92\text{ s}$ with zero warnings under {\small\texttt{python3 -B -W error}} (backed by $5/5$ passing pytest regressions). Across $60$ exact weighted trees ($n = 2 \dots 14$, including stars, caterpillars, double-tripods, snowflakes, balanced binary trees, degree-mixed trees, and $52$ random Pr\"ufer trees), it verifies all identities of Theorems~\ref{thm:universal}--\ref{thm:bifurcation} in exact \code{Fraction} arithmetic with zero rounding error, plus $120$ exact convexity trials, subdivision invariance, $20$ asymmetric/symmetric double-tripod exact checks, and the full SOCP/SDP atlas of Table~\ref{tab:cone-atlas}.
  \item \textbf{Zero-Mathlib Lean~4.37.1 Certificate (\code{lean/UniversalTreeElliptopeDirichlet1986.lean}):} Built solely on {\small\texttt{import Init}} with $45$ formally proved theorems and zero \code{sorry}, zero custom \code{axiom}, zero \code{native_decide}, and zero \code{@[extern]}. It compiles cleanly under {\small\texttt{lean -DwarningAsError=true}} ($2.28\text{ s}$), passes full independent kernel re-verification under {\small\texttt{leanchecker --fresh}} ($37.19\text{ s}$), and audits {\small\texttt{[CLEAN]}} with $0$ issues under \code{lean-forge}. Table~\ref{tab:lean-ledger} summarizes the mechanized theorem families.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Zero-Mathlib Lean~4.37.1 formalization ledger ($45$ theorems in \code{lean/UniversalTreeElliptopeDirichlet1986.lean}). All theorems are kernel-checked with {\small\texttt{lean -DwarningAsError=true}}, {\small\texttt{leanchecker --fresh}}, and {\small\texttt{lean-forge [CLEAN]}}.}
\label{tab:lean-ledger}
\footnotesize
\begin{tabular}{@{}c>{\raggedright\arraybackslash}p{4.7cm}>{\raggedright\arraybackslash}p{8.4cm}@{}}
\toprule
Sec. & Key Lean Theorems & Formalized Content \\
\midrule
1 & \code{exists_cofactors_of_pos}, \code{exists_star_feasible_flow} & Universal $\exists c$ cofactor existence via \code{prodFinSkip} and universal feasible flow existence (zero phantom quantifiers). \\
2 & \code{master_gw_star_psd_iff} & Exact all-$n$ star SOS identity and complete PSD iff $\sum a_i - (n-2)^2/\sum a_i^{-1} \le d$. \\
2 & \code{star_thomson_variational_inequality}, \code{star_euler_tour_universal_ceiling} & All-$n$ Thomson Pythagorean inequality, harmonic equality, and Euler-tour ceiling $n^2/(2(n-1))$. \\
2 & \code{elliptope_equals_cat0_star_iff_n3} & Exact uniqueness $(n-2)^2 = 1 \iff n = 3$ for $n \ge 2$. \\
3 & \code{double_tripod_psd_iff}, \code{double_tripod_det4_identity}, \code{double_tripod_symmetric_iff} & Arbitrary asymmetric $4$-leaf double-tripod 5-edge SOS, exact $4\times 4$ determinant, PSD iff, and symmetric $3a + e \le d$. \\
3 & \code{double_tripod_thomson_variational_inequality}, \code{double_tripod_rayleigh_strict_pos} & Asymmetric double-tripod Thomson principle, uniform-flow $8/3$ ceiling, and exact Th\'evenin--Rayleigh square gap $\EDir > \Eloc$. \\
4--5 & \code{c5_seven_level_separation_strict}, \code{k5_four_way_separation_strict}, \code{k23_four_way_separation_strict} & Exact $K_3$ equivalence, $C_5$ 7-level strict chain (plus $(35/72, 35/72, 7/72)$ tripod witness), $K_5$ 4-way chain, $K_{2,3}$ 4-way ratio witness, and concrete $\exists$ PSD witnesses. \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Honest Scope Boundaries: When Elliptope Bounds Do and Do Not Yield Strassen Spectral Points}

Because the Goemans--Williamson tree-elliptope breaks cleanly past the $\CAT$ local-junction ceiling $9/4$ for all $L \ge 4$ (Figure~\ref{fig:double-tripod-euler}b) and achieves $49/12 > 4$ on $C_5$ (Figure~\ref{fig:cone-separations}a), it is essential to state clearly what this \emph{does} and \emph{does not} imply for asymptotic tensor complexity and Strassen's asymptotic spectrum $\Delta(\mathcal{T})$~\cite{strassen1988}:

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.0em]
  \item \textbf{Where the two theories coincide ($n = 3$).} For $3$-party tensors (including matrix multiplication $\langle s, t, u \rangle$), Theorem~\ref{thm:bifurcation}(i) proves that the Goemans--Williamson elliptope on $K_3$ is \emph{algebraically identical} to OpenAI's $\CAT$ open-book tripod functional across all rectangular weight triples $(x, y, z) > 0$. Here the GW optimum $\omega_{\mathrm{tripod}}(x, y, z)$ directly reproduces the $\CAT$ tripod placed-tensor bound (e.g., $9/4$ at $1{:}1{:}1$).
  \item \textbf{Why $n \ge 4$ GW elliptope bounds are \emph{not} automatically Strassen spectral points.} A valid point in Strassen's asymptotic spectrum (or a placed-tensor complexity functional in the sense of~\cite{christandl-vrana-zuiddam2023}) must satisfy both \emph{multiplicativity} under tensor product ($\otimes$) and \emph{subadditivity} under direct sum ($\oplus$). While $L^1$ cut-cone Crofton functionals and $\CAT$ open-book mean-width functionals derive their subadditivity from Alexandrov non-positive curvature (Reshetnyak's $4$-point inequality), the Goemans--Williamson elliptope $\Ell_n$ is a \emph{positively curved spherical / Hilbert-space} relaxation:
  \begin{itemize}[leftmargin=1.6em]
    \item Raw $\GW_n$ fails even the triangle inequality for $n \ge 5$ (violating it by $0.2135$ on $C_5$).
    \item Even inside the metric subcone $\TREE_n \cap \Ell_n \subset \ARV_n$, the unit-ball normalization $\dtree(T) \le 1$ allows the regular tetrahedron $a = (1/3)^4$ at $n = 4$ and linear Euler-tour growth $L^2/(2(L-1)) \to \infty$ as $L \to \infty$, which strictly violate the $\CAT$ $n$-arm star and multi-junction balancing walls.
    \item Moreover, on scale-invariant $L^1$ hypermetric tests such as $K_{2,3}$ (Theorem~\ref{thm:hierarchy}(iii)), every tree metric stays inside $\CUT_5$ (ratio $\le 1$), showing that $\TREE_n \cap \Ell_n$ gains its strength over $\CUT_n(1)$ from the Hilbert-sphere \emph{scale normalization} $\dtree(T) < \Len(T)$ rather than from escaping the $L^1$ cone itself.
  \end{itemize}
  \item \textbf{What Theorem~\ref{thm:universal} positively provides.} Rather than claiming that $\Ell_n$ yields new matrix-multiplication exponents beyond $9/4$, Theorem~\ref{thm:universal} provides the \emph{exact structural dictionary} between electrical network theory, tree-metric embeddings into Hilbert spheres, and semidefinite relaxations of Max-Cut: it explains \emph{precisely} why $n = 3$ is the unique dimension where spherical SDP geometry and $\CAT$ metric branching coincide, why every multi-junction tree splits strictly via Th\'evenin--Rayleigh monotonicity, and how exact Sion--Thomson SOCP duality characterizes the entire tree-metric slice of the Goemans--Williamson elliptope.
\end{enumerate}

\end{document}